\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Hearing negative Sobolev regularity from one heat trace}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath,amssymb}

\usepackage{booktabs}

\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  Can a single spectrum measure the roughness of a potential whose square has infinite integral? On a smooth closed manifold of any dimension we assume only that the free and perturbed quadratic forms have the same domain. The spectrum then detects membership in $H^s$ for every $-1<s\le 0$. A positive term with two copies of the potential controls all higher interactions.

For infinitesimal form perturbations we also recover the exact leading constant of regularly varying divergent energy growth, in both directions. An inverse-square defect shows why the constant can fail at critical size even when the membership test survives. Additional observations at opposite weak couplings restore it. For Gaussian fields with Riesz covariance in the stated range, one spectrum gives the singularity exponent and integrated intensity.

\end{abstract}

\section{A point defect as a tuning fork}

Can the energy levels of a particle detect irregularities of a
medium without a second experiment in empty space? For bounded potentials
the classical heat coefficients already detect regularity~\cite{sz,smith}.
We examine what takes their place when even the first square integral
diverges.

On a circle a point potential \(g\delta_x\) has no square integrable density. Nevertheless its total squared Fourier coefficients up to energy \(L\) grow like a constant times \(g^2\sqrt L\). We will hear this growth as a term of order \(t^{3/2}\) in the normalized heat trace. A square integrable potential would first contribute quadratically at order \(t^2\).

Here is the question in any dimension. On a smooth closed Riemannian manifold of dimension \(d\) take \(H=-\Delta/2\) with real orthonormal eigenfunctions \(\phi_j\) and eigenvalues \(\lambda_j\). Suppose the real distribution \(V\) gives a closed lower bounded form \(H+V\) on the same domain \(H^1\) as \(H\), by extension from smooth functions. Equivalently, for some \(a_0,c,C>0\),

\[ c(H+a)\le H+V+a\le C(H+a),\quad a\ge a_0\]

in quadratic forms. Indeed equivalence of the shifted form norms follows by the closed graph theorem. Conversely the bounds extend the form with equivalent norm. We call \(V\) infinitesimal if these comparison constants can be taken arbitrarily close to one by increasing \(a_0\).

Testing the polarized form against the constant function gives \(V\in H^{-1}\). Write

\[ R_V(t)=(2\pi t)^{d/2}\operatorname{Tr}e^{-t(H+V)},\qquad
 N(L)=\sum_{\lambda_j\le L}|\langle V,\phi_j\rangle|^2 .\]

The data are the energy levels, including multiplicities. We remove only two terms,

\[ A=\lim_{t\downarrow0}R_V(t),\qquad
 b=\lim_{t\downarrow0}\frac{R_V(t)-A}{t},\qquad
 Y(t)=\frac{2}{t^2}\big(R_V(t)-A-bt\big).\]

In particular neither the unperturbed spectrum nor the potential is used to evaluate \(Y\).

There are two different inverse questions. Does the short-wave
energy diverge fast enough to lose a given Sobolev derivative?
If it does diverge, can we measure the leading coefficient?
The distinction matters already for an inverse-square singularity.

\begin{table}[ht]
\centering
\caption{What survives when the quadratic coefficient diverges. Exact recovery refers to the growth law in (1).}
\begin{tabular}{lll}
\toprule
\textbf{Assumption} & \textbf{One spectrum gives} & \textbf{Coefficient}\\
\midrule
Same form domain & Regularity thresholds & Can fail\\
Infinitesimal perturbation & Same thresholds & Exact in (1)\\
\bottomrule
\end{tabular}
\end{table}

The difficulty is that even the quadratic term can grow without
bound after normalization. We keep it as a positive measuring scale.
Interpolation around a trace bounds the higher terms against it.
A local kernel calculation~\cite{lud} then identifies which average
of the short-wave energy we measured.

We test the result on a circle~\cite{mm,kvz,kv} and on singular
Gaussian fields. The latter addresses the single-spectrum part of
Gaudreau Lamarre and Pan's Open Problem 3.4~\cite{glp}.

\section{The inverse theorem}\label{sec:1}

\begin{statementblock}{Theorem}{regularity}{Roughness from energy levels}

Both limits exist. For \(0<\sigma<1\),

\[ V\in H^{-\sigma}
 \quad\Longleftrightarrow\quad
 \int_0^1 t^{\sigma-1}|Y(t)|\,dt<\infty .\]

At the upper regularity endpoint \(V\in L^2\) exactly when \(Y\) stays bounded at zero. The following exact constants require the additional infinitesimal assumption. For \(0\le\alpha<1\), \(C>0\) and a positive measurable slowly varying function \(\ell\) with \(L^\alpha\ell(L)\to\infty\),

\[ \begin{aligned}
 N(L)&\sim C L^\alpha\ell(L)\\
 &\quad\Longleftrightarrow\quad
 Y(t)\sim C\,\Gamma(1+\alpha)
       \mathrm B(1-\alpha,1-\alpha)t^{-\alpha}\ell(1/t).
 \end{aligned}                                                     \tag{1}\]

Here \(\ell(cL)/\ell(L)\to1\) for each \(c>0\), and \(\mathrm B\) is the beta integral. Even if the underlying manifold is unknown, the dimension follows from the leading heat exponent.

At the remaining endpoint take a positive slowly varying \(\ell(L)\to0\). The quantity one recovers changes to a tail.

\[ \int_{(L,\infty)}\frac{dN(\lambda)}{\lambda}\sim\ell(L)
 \quad\Longleftrightarrow\quad
 Y(t)\sim 2t^{-1}\ell(1/t).                                          \tag{1a}\]

\end{statementblock}

We first show why these suffice. Put

\[ M(s)=\int e^{-s\lambda}\,dN(\lambda),\qquad
 Q(t)=\int_0^1 M(tu(1-u))\,du .\]

The main calculation gives, for nonzero \(V\),

\[ c Q(t)-C\le Y(t)\le C Q(t)+C .\]

For infinitesimal \(V\) this sharpens to

\[ Y(t)=Q(t)+O(1)+o(Q(t))                                           \tag{2}\]

For \(V=0\) the free trace gives the bounded case. The weight \(\int_0^1 e^{-xu(1-u)}du\) is comparable to \((1+x)^{-1}\) by restricting to \(0\le u\le1/2\) and using \(u/2\le u(1-u)\le u\). Thus \(Q(t)\) is finite, \(tQ(t)\to0\) by dominated convergence, and \(Q(0+)=\|V\|_2^2\) with infinity allowed. Integrating this weight against \(t^{\sigma-1}\) on \((0,1)\) gives a quantity comparable to \((1+\lambda)^{-\sigma}\) at frequency \(\lambda\). This proves the membership tests.

The Laplace-Stieltjes Tauberian theorem of Karamata identifies the first line of (1) with \(M(t)\sim C\Gamma(1+\alpha)t^{-\alpha}\ell(1/t)\). Averaging gives the beta factor by dominated convergence, using Potter bounds with exponent \(\alpha+\eta<1\). For the reverse implication the averaging has a simple inverse. Substitute \(s=4tu(1-u)\) and integrate twice.

\[ 2\sqrt t\,Q(4t)=\int_0^t\frac{M(s)}{\sqrt{t-s}}\,ds,\qquad
 \int_0^t\frac{2\sqrt v\,Q(4v)}{\sqrt{t-v}}\,dv=\pi\int_0^t M(s)\,ds .\]

The second identity uses \(\mathrm B(1/2,1/2)=\pi\). Under the second line of (1), (2) gives the same asymptotic for \(Q\). Scaling \(v\) by \(t\) gives the primitive of \(M\) asymptotic to \(C\Gamma(1+\alpha)t^{1-\alpha}\ell(1/t)/(1-\alpha)\). The constant follows also by applying the identity to \(M(s)=s^{-\alpha}\). Monotonicity of \(M\) recovers its asymptotic by bounding it between averages on \([(1-h)t,t]\) and \([t,(1+h)t]\) and sending \(h\) to zero. Karamata now yields the first line.

For (1a) put \(J(t)=\int_0^t M(s)\,ds\) and let \(T(L)\) denote the tail on the left. Fubini gives

\[ J(t)=t N(0)+t\int_0^\infty e^{-tL}T(L)\,dL .\]

Karamata and monotonicity of \(T\) give \(T(L)\sim\ell(L)\) exactly when \(J(t)\sim\ell(1/t)\). This follows by applying the theorem to the primitive of \(T\) and again squeezing by difference quotients. If \(Q(t)\sim 2t^{-1}\ell(1/t)\), the second integral identity above gives this asymptotic for \(J\) since the rescaled beta integral is now \(\pi\). Conversely, in the first identity the integral up to \(\epsilon t\) lies between \(J(\epsilon t)/\sqrt t\) and \(J(\epsilon t)/\sqrt{(1-\epsilon)t}\). The rest is at most \(2\sqrt t\,M(\epsilon t)=o(J(t)/\sqrt t)\) for fixed \(\epsilon>0\), by monotonicity and \(J(\epsilon t)-J(\epsilon t/2)=o(J(t))\). Send \(\epsilon\) to zero and use (2). The conclusion recovers an integrated tail, without differentiating a slowly varying function.

For a circle of length \(l\), the frequencies are \(2\pi n/l\) and the squared complex Fourier coefficients of the point defect are \(g^2/l\). Thus \(C=g^2\sqrt2/\pi\), \(\alpha=1/2\). The correction in \(R_V\) after its linear term is \(g^2\sqrt{\pi/8}\,t^{3/2}\).

An independent calculation checks both the sign and the factor of two. The free diagonal resolvent on the circle is \(G(z)=\coth(l\sqrt{2z}/2)/\sqrt{2z}\) by summing the line kernel over windings. The rank-one resolvent identity gives the relative trace

\[ \partial_z\log(1+gG(z))=
 -\frac{g}{2\sqrt2}z^{-3/2}+\frac{g^2}{4}z^{-2}+O(z^{-5/2}).\]

These are exactly the Laplace transforms of the two predicted terms after dividing by \(\sqrt{2\pi t}\).

\section{Paying for only two insertions}\label{sec:2}

The first obstacle is that direct iteration of the heat equation may differentiate a singular potential at every step. Instead put all the smoothing next to one pair of potential insertions. The following estimate uses no local geometry.

\begin{statementblock}{Lemma}{bound}{A pair controls the trace}

Let \(H\ge0\) have compact resolvent with \((1+H)^{-(m-1)}\) trace class for an integer \(m\ge2\). Let \(V\) be any symmetric form perturbation with the same form domain as above. Put

\[ R_a=(H+a)^{-1},\quad B_a=R_a^{1/2}VR_a^{1/2},\quad
 \delta(a)=\|B_a\| .\]

Thus \(\delta\) is bounded at infinity, tending to zero exactly for infinitesimal perturbations. The linear and quadratic terms of the unnormalized heat trace are

\[ L(t)=-t\sum_i e^{-t\lambda_i}V_{ii},\qquad
 U(t)=\frac{t^2}2\sum_{i,j}|V_{ij}|^2
  \int_0^1 e^{-t[(1-u)\lambda_i+u\lambda_j]}\,du ,\]

where \(V_{ij}\) are form entries. For sufficiently small \(t\),

\[ \left|\operatorname{Tr}(e^{-t(H+V)}-e^{-tH})-L(t)-U(t)\right|
 \le C_m \delta(1/t)
       \int_0^\infty e^{-v}v^{m-2}U(tv)\,dv .                      \tag{3}\]

Here constants may also depend on the form comparison constants. For a lower bound without a small parameter we have

\[ \operatorname{Tr}(e^{-t(H+V)}-e^{-tH})-L(t)\ge c U(2t).              \tag{3a}\]

\end{statementblock}

It suffices to prove these bounds in a finite spectral truncation with constants independent of size. Ritz eigenvalues converge by the form core property and the lower form bound gives a summable heat majorant at fixed time. The linear term converges absolutely. The positive terms pass by monotone convergence, with finiteness also following from the bounds below.

In finite dimension, time ordering in Duhamel\textquotesingle s formula gives \(L,U\). The two possible orders in the quadratic term are exchanged by \(u\mapsto1-u\), giving the factor \(1/2\). For (3a) let \(\psi_j,\mu_j\) be the perturbed orthonormal eigenvectors and levels. Insert them into the trace difference after subtracting \(L\). Each squared overlap is multiplied by the Taylor remainder of \(e^{-x}\) from \(x=t\lambda_i\) to \(y=t\mu_j\). Using \((\mu_j-\lambda_i)\langle\psi_j,\phi_i\rangle=\langle\psi_j,V\phi_i\rangle\) gives the exact sum

\[ t^2\sum_{i,j}|\langle\psi_j,V\phi_i\rangle|^2
 \int_0^1(1-v)e^{-(1-v)x-vy}\,dv .\]

For \(y\ge-1/2\) the integral dominates \(c e^{-x}/(1+y)\) by restricting to \(0<v<1/[4(1+y)]\). Summing in \(j\) now gives the perturbed inverse \((1+t(H+V))^{-1}\), which dominates a fixed multiple of the free one by form comparison. Back in the free basis, symmetrize in the indices. For \(0\le x\le z\),

\[ \int_0^1 e^{-2[(1-v)x+vz]}\,dv
 \le C\frac{e^{-2x}}{1+z-x}\le C'\frac{e^{-x}}{1+z}.\]

This proves (3a), including coincident eigenvalues.

For (3) use inverse Laplace transformation on \(\operatorname{Re}z=a=1/t\) with the \(m\)th resolvent power, whose inverse transform is \(t^{m-1}e^{-t(H+V)}/(m-1)!\). Put \(b=|z|\). Set \(C=(H+b)(H+z)^{-1}\) and \(G=R_b^{-1/2}(H+V+z)^{-1}R_b^{-1/2}\). Both have bounded norm uniformly by form comparison and spectral calculus, since \(|h+z|\ge c(h+b)\) on either spectrum. Also \(\delta(b)\le\delta(a)\) by factoring through \(R_a^{1/2}\). Use the finite identity

\[ G=C-C B_b C+C B_b C B_b C-C B_b C B_b G B_b C .\]

No convergent power series is required. Take the trace of \((G R_b)^m\). A word with \(k\ge2\) insertions of \(B_b\) is bounded by

\[ C_m\delta(b)^{k-2}D_m(b),\quad D_m(b)=\operatorname{Tr}(R_b^m B_b^2).\]

Here is the reason two factors suffice even for a very long product. First ignore the commuting factors \(C\). Write \(R=R_b\), \(B=B_b\). For three insertions a typical redistribution looks like

\[ \begin{aligned}
 &\operatorname{Tr}(B R^{u} B R^{v} B R^{w}),
       \quad u+v+w=m,\quad u,v,w\ge0,\\
 &\hspace{12pt}\text{at }(m,0,0)\colon\quad
 \operatorname{Tr}\big[(B R^{m/2})(R^{m/2}B) B\big].
 \end{aligned}\]

At this vertex the first two factors each have squared Hilbert-Schmidt norm \(D_m(b)\). The third costs only \(\delta(b)\). The point of interpolation is to obtain the same bound when none of the three gaps contains enough smoothing on its own.

For the general word distribute real powers of \(R_b\) in the gaps between successive \(B_b\)\textquotesingle s that contain only commuting factors \(C,R_b\), with nonnegative exponents summing to \(m\). A gap with \(G\) contains no \(R_b\) and is left alone. Allow arbitrary imaginary powers in the commuting gaps.

To compare allocations \(u\) and \(v\), use the exponents \((1-z)u+zv\) on the strip \(0\le\operatorname{Re} z\le1\). On either boundary the extra imaginary powers are among those already allowed. The three-lines theorem makes the supremum of the absolute trace over these powers log convex along the segment. Every allocation is a convex combination of vertices, so a bound at the vertices suffices.

At a vertex split \(R_b^m\) in half and put the two adjacent \(B_b\)\textquotesingle s in Hilbert-Schmidt norm with their halves. All other factors cost operator norms. The commuting \(C\) and imaginary powers can be placed next to the halves without altering the bound.

There are at most \(4^m\) words and \(\delta\) is bounded. Summing \(k\ge3\) costs at most \(C_m\delta(a)D_m(b)\) for \(a\) large. The lower degrees invert to the free, linear and quadratic terms by differentiation in a scalar multiplying \(V\). To integrate the bound, expand

\[ D_m(b)=\sum_{i,j}
 \frac{|V_{ij}|^2}{(b+\lambda_i)^{m+1}(b+\lambda_j)} .\]

Since \(b\ge(a+|\operatorname{Im}z|)/\sqrt2\), integration in \(\operatorname{Im}z\) costs at most \(C_m D_{m-1}(a)\) by keeping the last denominator fixed. Finally

\[ D_{m-1}(a)\le
 \frac1{(m-2)!}\int_0^\infty e^{-as}s^{m-2}U(s)\,ds .\]

The right side is the quadratic coefficient of the trace of the \((m-1)\)st resolvent power. Its real words have nonnegative traces by summing squared matrix entries. One word puts both insertions in the same factor and gives the left side. Conversely each word is at most \(D_{m-1}(a)\) by the same interpolation, so the integral is finite. Finiteness of \(U(t)\) follows by comparing its integrand divided by \(t^2\) to earlier times. Multiplying by the inversion prefactor and changing variables proves (3).

\section{The two short segments of a loop}\label{sec:3}

Return to the Laplacian. This is the only place where the product structure of multiplication by \(V\) matters.

\begin{statementblock}{Lemma}{product}{Local product comparison}

With the notation of Lemma \ref{thm:bound} and Theorem \ref{thm:regularity},

\[ \frac{2(2\pi t)^{d/2}}{t^2}U(t)=Q(t)+o(1).                         \tag{4}\]

In fact the assertion about the quadratic expression holds for every real \(H^{-1}\) distribution.

\end{statementblock}

\textbf{Proof.} Write \(p_s\) for the free kernel, \(s=tu\), \(w=t-s\) and \(r=sw/t\). By eigenfunction expansion the left side pairs \(V\otimes V\) with the average in \(u\) of

\[ K=(2\pi t)^{d/2}p_s(x,y)p_w(x,y).\]

For fixed \(0<u<1\) the kernels are smooth and the spectral sums converge with derivatives. The comparison kernel for \(Q\) is \(p_r\). In Euclidean space these kernels agree exactly. On a manifold the only dangerous term at either endpoint of the average is a diagonal multiplier.

Near the diagonal write \(p_s=g_s a_s\) with \(g_s=(2\pi s)^{-d/2}\exp(-\operatorname{dist}(x,y)^2/(2s))\). The amplitudes extend smoothly to time zero there, with \(a_0(x,x)=1\) and vanishing first spatial derivatives on the diagonal by symmetry. We use \href{https://arxiv.org/pdf/1607.05152\#page=2}{Ludewig, Theorem 1.1} with derivatives on a fixed closed tubular neighborhood inside the injectivity radius. Away from it the kernels and their fixed derivatives decay exponentially at small time by the standard off-diagonal heat estimates.

Remove the multiplier \(\eta_t(x)=a_t(x,x)-1=O(t)\) in smooth norms. Then

\[ K-(1+\eta_t(x))p_r=g_r F,\qquad
 F=a_s a_w-a_t(x,x)a_r .\]

For \(s\le t/2\) the diagonal value of \(F\) is \(O(s)=O(r)\) since it vanishes at \(s=0\). Its first spatial derivatives on the diagonal are \(O(t)\) by the vanishing at zero time. Second derivatives stay bounded. The other half is symmetric in the times. With \(h=\operatorname{dist}(x,y)\) this gives

\[ |F|\le C(r+th+h^2),\quad |\nabla F|\le C(t+h).\]

Consequently the difference kernel and its derivatives up to one in each variable have absolute row and column integrals bounded by \(C(1+t/\sqrt r)\). Each derivative of \(g_r\) costs \(O(r^{-1/2})\) after Gaussian widening, and each \(h\) gains \(O(\sqrt r)\). The bound integrates uniformly over \(u\). Write \(V=f+\operatorname{div}B\) with \(f,B\in L^2\). Integration by parts and the Schur test now bound the averaged error by \(C\|V\|_{H^{-1}}^2\), also bilinearly. For smooth \(V\) it goes to zero by the undifferentiated bound \(C(r+t\sqrt r)\). Density gives \(o(1)\) for every \(V\).

For the removed multiplier, Cauchy-Schwarz after averaging bounds the error by \(\sqrt{Q_{\eta_t V}(t)Q_V(t)}\), using subscripts for the input. The frequency weight bound gives \(Q_{\eta_t V}(t)\le Ct^{-1}\|\eta_t V\|_{H^{-1}}^2=O(t)\), whereas \(Q_V(t)=o(t^{-1})\). This proves (4).

\textbf{Completion of Theorem \ref{thm:regularity}.} Choose \(m>d/2+2\). For nonzero \(V\) the function \(Q\) is bounded below near zero and \(Q(tv)\le C\max(1,1/v)Q(t)\) by the same weight comparison. Equations (3) and (4) bound the error beyond two by \(O(\delta(1/t)t^{2-d/2}Q(t))\) in the unnormalized trace. Equation (3a) gives the lower bound since \(Q(2t)\) is comparable to \(Q(t)\). Indeed the worst power of \(v\) at zero inside the integral is \(m-1-d/2\), and at \(tv\) bounded away from zero \(U(tv)\) grows at most quadratically. Finally the normalized linear term is \(-t\langle V,a_t(x,x)\rangle=-t\langle V,1\rangle+O(t^2)\). The free trace has a smooth expansion beginning at volume. Since \(tQ(t)\to0\), the two limits defining \(A,b\) exist. Their subtraction gives the two-sided inequality and, if \(\delta(1/t)\to0\), (2).

\section{Why the critical distinction is necessary}\label{sec:4}

Take a flat three-dimensional torus. Near one point let \(V=g/|x|^2\) with \(g>0\), multiplied by a nonnegative smooth radial cutoff equal to one there and supported in a coordinate ball. The local Hardy inequality gives the common form domain. Testing bumps dilated into the point shows that the perturbation is not infinitesimal. Its Fourier coefficients satisfy \(\widehat V(k)\sim c g/|k|\) with \(c>0\) depending on normalization. Indeed the radial transform reduces after multiplication by \(|k|\) to a constant times \(\int_0^\infty \chi(r)\sin(|k|r)\,dr/r\), which tends to \(\pi/2\) by the Dirichlet integral. Lattice counting gives \(N(L)\sim C_g\sqrt L\).

Nevertheless the forward constant in (1) fails. Under the free loop integral put \(X=\int_0^t V(Z_s)\,ds\). The normalized quadratic prediction exceeds the actual normalized correction after the linear term by the normalized integral of

\[ 1-X+X^2/2-e^{-X}.\]

This follows first for bounded truncations by Feynman-Kac and then by monotone convergence of the forms and moments. The heat traces converge by eigenvalue convergence and domination by the free trace. For the quadratic moment the positive kernel formula in Lemma \ref{thm:product} applies by monotone convergence, since at positive segment lengths \(V\) is integrable and the paired kernel is smooth. The displayed function is increasing and strictly positive for \(X>0\).

Restrict to zero winding and \(2\sqrt t<|x|<3\sqrt t\). With probability bounded below the bridge stays within \(\sqrt t\) of its start, so \(X\ge g/16\). In the normalized trace zero winding has spatial density one. Thus the discrepancy is at least \(c_g t^{3/2}\), the very order of the predicted term. This rules out the universal constant at critical size. It does not rule out differently calibrated inverse tests.

\subsection{Recovering the lost coefficient by varying the coupling}\label{recovering-the-lost-coefficient-by-varying-the-coupling}

There is a way to measure the quadratic part even for this defect. Allow observations at opposite weak couplings and a free reference. For \textbf{any} nonzero real \(h(t)\to0\) and every nonzero \(V\) with common form domain,

\[ \frac{R_{h(t)V}(t)+R_{-h(t)V}(t)-2R_0(t)}
      {h(t)^2t^2}
 = Q(t)\big(1+O(h(t)^2)\big)+o(1).\]

Indeed \(\delta(1/t)\) for the unscaled perturbation stays bounded. The resolvent expansion in the proof of Lemma \ref{thm:bound} may now be continued through degree three by two more substitutions. The odd terms cancel. Every remaining word has at least four insertions, so the bound there gains \(O(h^4)\) before division. The two scaled forms are uniformly comparable for small \(h\). Apply (4) and the same integrated estimate as in Theorem \ref{thm:regularity}. Thus the equivalences (1) and (1a) hold with this reading throughout the common-domain class. This requires a family of spectra, and an additive error in each normalized trace is amplified by order \(1/(h^2t^2)\).

\section{One spectrum of a random medium}\label{sec:5}

A random field suggests a severe test. We want to recover the spatial singularity from one set of energy levels without repeated sampling, known geometry or known smooth background.

\begin{statementblock}{Corollary}{random}{A random medium}

On any smooth closed manifold take a real centered Gaussian distribution \(W\) whose covariance kernel satisfies

\[ |K(x,y)|\le C\operatorname{dist}(x,y)^{-\omega},\qquad
 \lim_{y\to x}\operatorname{dist}(x,y)^\omega K(x,y)=c(x)
 \quad\text{a.e. in }x,\]

where \(0<\omega<\min(2,d)\) and \(\int c>0\). The covariance is assumed positive semidefinite and represented by this locally integrable kernel, without an extra distribution supported on the diagonal. Add any bounded real potential to \(W\). Almost surely the resulting spectrum alone determines \(\omega\) and \(\int c\). In fact with \(Z\) a standard \(d\)-dimensional Gaussian,

\[ Y(t)\sim \mathrm B(1-\omega/2,1-\omega/2)\,
 \mathbb E|Z|^{-\omega}\left(\int c\right)t^{-\omega/2}.             \tag{5}\]

No independence or stationarity in the Laplace eigenbasis is required.

\end{statementblock}

\textbf{Proof.} First the operator meets the form hypothesis. For \(0<s\le1\), the covariance bound and the Gaussian heat bound give \(\sup_x\mathbb E|(e^{-sH}W)(x)|^2\le C s^{-\omega/2}\). Indeed the two integration points at distance below \(\sqrt s\) cost at most \(Cs^{-d/2}\int_0^{\sqrt s}r^{d-1-\omega}dr\) after integrating one heat density. Above that distance use the direct bound. Integrating the heat flow against \(s^{-1/2}e^{-s}/\sqrt\pi\) thus puts \((1+H)^{-1/2}W\) almost surely in every fixed finite \(L^p\), using Gaussian moments and \(\omega<2\). For \(p>\max(d,2)\) this gives \(W=f+\operatorname{div}B\) with \(f,B\in L^p\) by the order-zero multiplier bounds on smooth closed manifolds, applied to \((1+H)^{-1/2}\) and its gradient. Explicitly take \(f=(1+H)^{-1}W\), \(B=-\nabla f/2\). Pair against \(|u|^2\) and use Hölder with \(u\in L^{2p/(p-2)}\). Compact Sobolev embedding and Young\textquotesingle s inequality give the required infinitesimal bound.

Next, by the local heat asymptotic and scaling,

\[ \mathbb E M_W(s)=\int p_s(x,y)K(x,y)\,dx\,dy
 \sim s^{-\omega/2}\mathbb E|Z|^{-\omega}\int c .\]

In normal coordinates the majorant after rescaling is \(C e^{-c'|z|^2}|z|^{-\omega}\). The covariance operator is bounded by the Schur test. Hence the variance of this Gaussian squared norm is at most \(2\|K\|_{\rm op}\mathbb E M_W(s)\) by diagonalizing the covariance of \(e^{-sH/2}W\). The ratio to the mean converges almost surely to one along times where the continuous mean crosses \(n^2\), by Chebyshev and summability. Monotonicity fills the intervening times. Adding an \(L^2\) background changes \(\sqrt{M_W(s)}\) by at most its norm. The beta averaging in (2) proves (5).

A concrete example has covariance \((1+H)^{-(d-\omega)/2}\). Its heat integral and the local Gaussian formula give the required singularity by scaling the integration time by distance squared. At \(\omega=2\) the estimate for the half inverse no longer integrates. Planar white noise in particular lies outside the argument.

\section{A test by nonlinear dynamics}\label{sec:6}

On a circle, consider periodic Korteweg-de Vries evolution \(\partial_s u=-\partial_x^3 u+6u\partial_xu\) at arbitrary real \(H^{-1}\) data. The spectrum of \(-\partial_x^2+u\) is preserved. This follows from the Lax equation at smooth data and approximation by the \href{https://annals.math.princeton.edu/2019/190-1/p04}{continuous rough flow of Kappeler and Topalov, also constructed by Killip and Visan}. Continuity of the form in \(H^{-1}\) follows from the one-dimensional \(H^1\) product estimate. Use \(V=u/2\) in our normalization.

Does conservation control a diverging quadratic reading in \textbf{absolute} error? For every pair \(V,U\) of real \(H^{-1}\) potentials with identical periodic spectrum on the same circle we have, uniformly over the isospectral set,

\[ |Q_U(t)-Q_V(t)|\le C t^{3/4}Q_V(t)^{3/2}                            \tag{6}\]

for all sufficiently small \(t\). In particular if \(Q_V(t)=o(t^{-1/2})\), the difference goes to zero uniformly over all evolution times, including when neither field is square integrable. For example Fourier coefficients of modulus \((1+|n|)^{-1/2}\) give logarithmic divergence.

\textbf{Proof.} The fixed spectrum bounds the \(H^{-1}\) norm uniformly. It gives the mean by the linear heat coefficient and a common lower form bound. For every real smooth \(h\) of unit \(H^1\) norm, apply that bound to \(\sqrt{1\pm c h}\) with \(c>0\) fixed small by Sobolev embedding. Both test functions have bounded \(H^1\) norm. Their squares give the desired two-sided bound on \(\langle V,h\rangle\).

To justify the form hypothesis and quantify (3), use the Fourier basis on the circle. For \(a=1/t\),

\[ \delta(a)^2\le \|B_a\|_{\rm HS}^2
 \le C\sum_n|\widehat V_n|^2\sum_j
      \frac1{(a+j^2)(a+(j-n)^2)}
 \le C t^{3/2} Q_V(t).\]

Indeed one denominator is at least a fixed multiple of \(a+n^2\) and the reciprocal of the other sums to \(O(a^{-1/2})\). Thus every \(H^{-1}\) potential qualifies, independently of the preceding mean argument. On the isospectral set \(\delta(1/t)=O(t^{1/4})\) uniformly. \href{https://arxiv.org/pdf/1708.05362\#page=9}{Killip, Visan and Zhang, Proposition 2.1 (19) and Corollary 2.2 (22)} already give the exact periodic Hilbert-Schmidt identity and weighted bounds. See also \href{https://arxiv.org/pdf/1802.04851\#page=13}{Killip and Visan, equation (2.4)} on the line. The resolvent method and control of weighted Fourier energy are prior work.

In (4) the circle product error is \(O(e^{-c'/t}\|V\|_{H^{-1}}^2)\). To see this, expand each heat kernel as a sum over translates on the line. Equal translates in the product give exactly the periodized \(p_r\). For unequal translates group by their integer difference \(j\ne0\). Completing the square gives a shifted periodized \(p_r\) times \(\exp(-j^2 l^2/(2t))\) for circle length \(l\). Its pairing in absolute value is bounded by \(M(r)\) times that exponential, by translation invariance and Cauchy-Schwarz. Thus the averaged error is at most \(Ce^{-c/t}Q_V(t)\). This bound also gives the uniform small-time comparison for \(U(s)\) in (3), where \(U(s)\) denotes the quadratic trace term. At large \(s\) the ratio \(U(s)/s^2\) is decreasing, so the same comparison at one fixed time suffices.

Subtracting the exact common free and linear terms, the rescaled remainder therefore equals \(Q_V(t)\) with error at most \(C(t^{3/4}\sqrt{Q_V(t)}+e^{-c/t})Q_V(t)\). First the relative error tends to zero uniformly, so the readings are comparable. Unless the set contains only zero they are uniformly bounded below at small time by comparison to one nonzero member. An isospectral partner of zero must vanish by this same estimate. Comparing the two errors proves (6). The conclusion controls this smoothed energy and gives no pointwise control on individual Fourier coefficients.

\section{Comparison}\label{sec:7}

\href{https://arxiv.org/abs/1411.5420}{Smith and Zworski} and \href{https://arxiv.org/pdf/1809.05614\#page=2}{Smith, Theorem 1.1 and Section 2} link finite heat expansions to Sobolev regularity for bounded potentials. The pair of heat kernels and the parameter \(u(1-u)\) already appear in that method. Here the leading quadratic coefficient can diverge. The proposed additions are the relative estimate (3) under form comparison, its use at negative regularity and the two-way recovery of the growth law. Higher regularity of bounded inputs is outside this theorem. In one dimension, negative regularity from Hill gap lengths is classical. See \href{https://arxiv.org/pdf/1501.00712\#page=4}{Mikhailets and Molyboga, (15)-(18)}. The present test uses one heat trace in every dimension and requires no gap labeling. The periodic application isolates the absolute bound (6) for the heat weight.

\href{https://arxiv.org/pdf/2507.06186\#page=11}{Gaudreau Lamarre and Pan, Open Problem 3.4} ask about manifolds and more general singular noises. Equation (5) gives a single-spectrum analogue for the indicated range on closed manifolds. It concerns the trace and recovery of the leading noise parameters. It does not supply every moment estimate, address boundary conditions or cover the renormalized white noise problem in two dimensions.

\section*{Contributions and review}
The author directed the research and contributed ideas that shaped the proof strategy. OpenAI coding agents developed the
arguments, compared them with prior work and drafted the manuscript.
A separate AI reader reconstructed the form estimates, kernel comparison,
endpoint inversion, critical example and random and periodic applications.
The manuscript has not undergone external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}